\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}
\usepackage{xcolor}

\definecolor{ink}{HTML}{1F2A44}
\definecolor{hot}{HTML}{C0392B}
\definecolor{cool}{HTML}{2E86C1}
\definecolor{mid}{HTML}{95A5A6}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\tikzset{
  v/.style={circle, draw=ink, fill=white, thick, inner sep=1.6pt},
  pv/.style={circle, draw=hot, fill=hot, inner sep=1.8pt},
  nv/.style={circle, draw=cool, fill=cool, inner sep=1.8pt},
  e/.style={ink, thick},
  pe/.style={hot, line width=1.8pt},
  ne/.style={cool, thick, dashed},
  lab/.style={font=\small, anchor=east},
}

\title[k-path Hamiltonian graphs]{Every $k$-path Hamiltonian graph is $(k-1)$-path Hamiltonian: Parsons's theorem
and a formal proof}
\author{Vamshi Jandhyala}
\date{Version 3, 27 December 2026 (version 2: 21 December 2026; version 1: 20 December 2026)}

\begin{document}

\begin{abstract}
A Hamiltonian graph of order $n$ is $k$-path Hamiltonian if every path of order exactly $k$ lies on a Hamiltonian
cycle. Zhang asked whether every $k$-path Hamiltonian graph is also $(k-1)$-path Hamiltonian. The answer is yes
for every $k$, and it follows at once from a 1978 theorem of Parsons on paths extendable to cycles; version~1 of
this note missed that theorem and presented the answer as new. We record the derivation from Parsons's theorem and
give a self-contained proof through an extension lemma whose hypothesis mentions no cycles: if every path of order
$m+1$ in a graph can be lengthened at both ends, then every path of order $m$ that meets a path of order $m+1$ can
be lengthened at one end. The extension lemma and the theorem for $3\le k\le n-1$ are formalised in Lean~4.
\end{abstract}

\maketitle

\section{The question}

All graphs are finite and simple. The \emph{order} of a path is its number of vertices. Following
Zhang~\cite{Z}, a Hamiltonian graph $G$ of order $n\ge 3$ is \emph{$k$-path Hamiltonian}, for $1\le k\le n$, if
for every path $P$ of order $k$ in $G$ there is a Hamiltonian cycle $C$ of $G$ such that $P$ lies on $C$, that is,
$P$ is a subpath of $C$. Every Hamiltonian graph is $1$-path Hamiltonian. The \emph{Hamiltonian extension number}
$\operatorname{he}(G)$ is the largest $k$ such that $G$ is $\ell$-path Hamiltonian for every $\ell\le k$.
The notion comes from Hamilton's observation that every path of order $5$ on the dodecahedron extends to a
Hamiltonian cycle; some path of order $6$ does not, although, as Zhang notes, Hamilton never mentioned
this~\cite[pp.~20--21]{Z}.

The definition counts paths of order exactly $k$, and nothing in it says that a graph which is $k$-path
Hamiltonian is also $(k-1)$-path Hamiltonian. Zhang~\cite[Problem~3.1]{Z} asked:

\begin{quote}
If $G$ is a $k$-path Hamiltonian graph for some $k\ge 2$, is $G$ also $(k-1)$-path Hamiltonian?
\end{quote}

\noindent
An affirmative answer would let $\operatorname{he}(G)$ be defined as the largest $k$ for which $G$ is $k$-path
Hamiltonian. Zhang records that the answer is yes when $\delta(G)\ge k-1$, since then every path of order $k-1$
lies on a path of order $k$, and that it had been verified for $2\le k\le 8$ and for
$k\in\{n,n-1,n-2\}$~\cite[p.~22]{Z}. Fujie, Bi and Zhang published proofs of the cases $k\in\{n,n-1,n-2\}$
\cite[Corollary~2.5]{FBZ16} and, through their characterisation of $(n-3)$-path Hamiltonian graphs, of the case
$k=n-3$~\cite[Corollary~3.15]{FBZ16}, and later restated the question as open in general~\cite[Problem~1.1]{FBZ}.
The older notion of a $k$-path Hamiltonian graph, studied for instance by Zamfirescu~\cite{Za}, asks this of every
path of length \emph{at most} $k$, where the question does not arise.

The question was in fact already settled. Parsons~\cite{Pa} proved that if a connected graph contains a path with
$r$ edges, and every path with $r$ edges lies on a cycle whose length belongs to a given set $S$, then every
shorter path is a subpath of a path with $r$ edges. A Hamiltonian graph is connected and contains paths of every
order up to $n$, so taking $r=k-1$ and $S=\{n\}$ shows that in a $k$-path Hamiltonian graph every path of order
$k-1$ lies on a path of order $k$, and hence on a Hamiltonian cycle. This gives the answer yes for every $k$,
including $k=n$, and Theorem~\ref{thm:main} and Corollary~\ref{cor:he} below are consequences of Parsons's
theorem. Version~1 of this note, which did not cite~\cite{Pa}, presented them as an answer to an open problem; that
claim is withdrawn.

\begin{theorem}\label{thm:main}
Let $G$ be a Hamiltonian graph of order $n\ge3$ and let $2\le k\le n-1$. If $G$ is $k$-path Hamiltonian, then $G$
is $(k-1)$-path Hamiltonian.
\end{theorem}

\begin{corollary}\label{cor:he}
If $G$ is $k$-path Hamiltonian then it is $\ell$-path Hamiltonian for every $\ell\le k$ (for $k=n$, using the
case recorded in~\cite{Z}). Hence
$\operatorname{he}(G)$ is the largest $k$ for which $G$ is $k$-path Hamiltonian.
\end{corollary}

What this note adds is an alternative, self-contained proof for $k\le n-1$, formalised in Lean~4 for
$3\le k\le n-1$, through a lemma whose hypothesis concerns open ends of paths rather than cycles; we have not
compared it with Parsons's proof. The extension-lemma proof does not cover $k=n$, since Lemma~\ref{lem:open} needs
$k<n$; that case follows from~\cite[Corollary~2.5]{FBZ16} or~\cite{Pa}. The case $k=2$
of the theorem holds because every Hamiltonian graph is $1$-path Hamiltonian. The work is in $3\le k\le n-1$, where the proof needs only two facts about paths of
order~$k$: both of their ends can be extended, and one of them passes through any given vertex. The first fact
alone forces every path of order $k-1$ that meets a path of order $k$ to extend at one end
(Lemma~\ref{lem:ext}), by a sequence of moves that grows a common stretch one vertex at a time. The rotation
used there is P\'osa's~\cite{P}.

\section{Paths with open ends}

Write a path as the sequence of its vertices, $Q=(q_1,\dots,q_r)$; its reverse $(q_r,\dots,q_1)$ is the same path.
An end of $Q$ is \emph{open} if it has a neighbour outside $V(Q)$. A path $P$ \emph{extends} if some vertex
$w\notin V(P)$ is adjacent to an end of $P$, so that $P$ is a subpath of a path one vertex longer.

\begin{lemma}\label{lem:open}
Let $G$ be $k$-path Hamiltonian of order $n$ with $k\le n-1$. Then both ends of every path of order $k$ are open.
\end{lemma}

\begin{proof}
Let $Q$ be a path of order $k$, lying on a Hamiltonian cycle $C$. Since $k<n$, the vertex of $C$ that follows the
last vertex of $Q$ and the vertex that precedes the first are not on $Q$, and they are neighbours of the two ends.
\end{proof}

The heart of the argument is the following lemma, which holds in any graph.

\begin{lemma}[Extension lemma]\label{lem:ext}
Let $m\ge1$ and suppose that both ends of every path of order $m+1$ in $G$ are open. Let $P$ be a path of order
$m$, and suppose some path of order $m+1$ contains a vertex of $P$. Then $P$ extends.
\end{lemma}

Call a path of order $m+1$ a \emph{long} path. Write $P=(p_1,\dots,p_m)$ and, for $a\le b$, let
$P[a,b]=(p_a,p_{a+1},\dots,p_b)$. Say a long path \emph{carries} $P[a,b]$ if these vertices appear on it
consecutively, in this order or in reverse. The hypothesis gives a long path carrying $P[i,i]$ for some $i$, and
the conclusion is exactly that some long path carries $P[1,m]$. So it suffices to show that a stretch carried by a
long path can be grown by one vertex at either end, unless that end is an end of $P$. Two moves do this, shown in
Figure~\ref{fig:moves}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.95cm]
  \node[lab] at (-0.4,0) {slide};
  \foreach \i in {0,...,6} \coordinate (a\i) at (\i,0);
  \draw[e] (a0)--(a1); \draw[pe] (a1)--(a2)--(a3); \draw[e] (a3)--(a4)--(a5)--(a6);
  \node[v] at (a0) {}; \foreach \i in {1,2,3} \node[pv] at (a\i) {}; \foreach \i in {4,5,6} \node[v] at (a\i) {};
  \coordinate (y) at (-0.9,-0.9);
  \draw[ne] (y)--(a0); \node[nv] at (y) {}; \node[font=\scriptsize, below] at (y) {$y$};
  \draw[mid, thick] (6,-0.25)--(6.3,0.25); \draw[mid, thick] (6,0.25)--(6.3,-0.25);
  \node[font=\scriptsize, anchor=west, align=left] at (6.6,0) {add $y$ at the front,\\ drop the last vertex};
  \begin{scope}[yshift=-2.2cm]
  \node[lab] at (-0.4,0) {append};
  \foreach \i in {0,...,6} \coordinate (b\i) at (\i,0);
  \draw[e] (b0)--(b1)--(b2)--(b3); \draw[pe] (b3)--(b4)--(b5)--(b6);
  \foreach \i in {0,1,2} \node[v] at (b\i) {}; \foreach \i in {3,...,6} \node[pv] at (b\i) {};
  \coordinate (x) at (7,0);
  \draw[ne] (b6)--(x); \node[nv] at (x) {}; \node[font=\scriptsize, below] at (x) {$p_{b+1}$};
  \draw[mid, thick] (-0.15,-0.25)--(0.15,0.25); \draw[mid, thick] (-0.15,0.25)--(0.15,-0.25);
  \node[font=\scriptsize, anchor=west, align=left] at (7.6,0) {$p_{b+1}$ off the path:\\ add it, drop the first};
  \end{scope}
  \begin{scope}[yshift=-4.4cm]
  \node[lab] at (-0.4,0) {rotate};
  \foreach \i in {0,...,6} \coordinate (c\i) at (\i,0);
  \draw[e] (c0)--(c1); \draw[e, mid, dashed] (c1)--(c2); \draw[e] (c2)--(c3); \draw[pe] (c3)--(c4)--(c5)--(c6);
  \foreach \i in {0,2} \node[v] at (c\i) {}; \foreach \i in {3,...,6} \node[pv] at (c\i) {};
  \node[nv] at (c1) {}; \node[font=\scriptsize, below] at (c1) {$p_{b+1}$};
  \draw[cool, thick] (c6) to[bend right=40] (c1);
  \node[font=\scriptsize, anchor=west, align=left] at (7.6,0) {$p_{b+1}$ on the path:\\ add the chord, drop the\\ edge after $p_{b+1}$};
  \end{scope}
\end{tikzpicture}
\caption{The moves of Lemma~\ref{lem:ext} on a long path (here $m+1=7$). Red: the carried stretch $P[a,b]$, ending at
$p_b$ on the right. Sliding moves the stretch one place to the right; appending or rotating then adds $p_{b+1}$
next to it.}\label{fig:moves}
\end{figure}

\begin{proof}[Proof of Lemma~\ref{lem:ext}]
\emph{Sliding.} Let $Q=(q_1,\dots,q_{m+1})$ be a long path. The first vertex $q_1$ has a neighbour $y\notin V(Q)$,
so $(y,q_1,\dots,q_m)$ is again a long path. Every stretch of consecutive vertices of $Q$ avoiding $q_{m+1}$ is
still consecutive in it, in the same order, one place further on. So if a long path carries $P[a,b]$, first reverse
it if necessary so that the stretch reads $p_a,\dots,p_b$ from left to right, and then slide repeatedly: this gives
a long path that ends with $p_a,\dots,p_b$ in this order.

\emph{Growing.} Suppose a long path $Q=(q_1,\dots,q_{m+1})$ ends with $p_a,\dots,p_b$, so $q_{m+1}=p_b$, and that
$b<m$. Let $x=p_{b+1}$, a neighbour of $p_b$ not in $P[a,b]$. Since $b-a+1\le m-1$, the stretch does not reach
$q_1$ or $q_2$.
\begin{itemize}
\item If $x\notin V(Q)$, then $(q_2,\dots,q_{m+1},x)$ is a long path carrying $P[a,b+1]$.
\item If $x\in V(Q)$, then $x=q_c$ with $c\le m+1-(b-a+1)$, before the stretch. Since $p_b=q_{m+1}$ is adjacent
  to $q_c$, the rotation
  \[
    (q_1,\dots,q_c,\;q_{m+1},q_m,\dots,q_{c+1})
  \]
  is a long path (when $c=m$, which forces $a=b$, it is $Q$ itself), and it contains $x,p_b,p_{b-1},\dots,p_a$
  consecutively. It carries $P[a,b+1]$.
\end{itemize}
Thus a long path carrying $P[a,b]$ with $b<m$ yields one carrying $P[a,b+1]$. Applying the same to the reverse of
$P$, a long path carrying $P[a,b]$ with $a>1$ yields one carrying $P[a-1,b]$. Starting from $P[i,i]$, grow to
$P[i,m]$ and then to $P[1,m]$. A long path carrying all of $P$ has exactly one further vertex, at one end of $P$,
and it is adjacent to that end. So $P$ extends.
\end{proof}

In fact both ends of $P$ are then open. If $(w,p_1,\dots,p_m)$ is a path, it is a long path, so its last vertex
$p_m$ has a neighbour outside it, hence outside $P$; and $w$ is a neighbour of $p_1$ outside $P$. The same holds
if $P$ extends at $p_m$.

The hypothesis is used only at the first vertex of a long path, once for every slide; since the reverse of a long
path is a long path, this is the same as asking for both ends to be open. Neither hypothesis of
Lemma~\ref{lem:ext} can be dropped. In the disjoint union of an edge and a $4$-cycle with $m=2$, every path of
order $3$ lies in the $4$-cycle and has both ends open, yet the edge, which meets no path of order $3$, does not
extend. Nor is one open end enough: in the graph formed by a triangle $abc$ and a path $c,d,e$ attached at $c$,
take $m=3$. Every path of order $4$ has an open end, yet the path $(a,c,b)$, which meets them, has neither end
open.

\section{Proof of Theorem~\ref{thm:main}}

Let $3\le k\le n-1$, let $G$ be $k$-path Hamiltonian, and let $P$ be a path of order $k-1$. By
Lemma~\ref{lem:open}, both ends of every path of order $k$ are open. Fix a Hamiltonian cycle $C$ and a vertex $p$ of
$P$; the $k$ consecutive vertices of $C$ starting at $p$ form a path of order $k$ through $p$. Lemma~\ref{lem:ext},
with $m=k-1$, now gives a vertex $w$ such that $P$ together with $w$ at one end is a path $Q$ of order $k$. As $G$
is $k$-path Hamiltonian, $Q$ lies on a Hamiltonian cycle, and $P$, a subpath of $Q$, lies on the same cycle. With
the case $k=2$ noted after Corollary~\ref{cor:he}, this proves the theorem. The corollary follows by induction on
$k-\ell$. \qed

\section{A remark for connected graphs}

Lemma~\ref{lem:ext} also gives a statement that does not mention Hamiltonian cycles.

\begin{corollary}\label{cor:conn}
Let $G$ be connected and $m\ge1$. Suppose that $G$ has at least one path of order $m+1$, and that every path of
order $m+1$ in $G$ has both ends open. Then every path of order $m$ has both ends open. Consequently the same holds
for every order up to $m+1$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:ext} it is enough to find a long path meeting $S=V(P)$, for a path $P=(p_1,\dots,p_m)$. Take
any long path $Q=(q_1,\dots,q_{m+1})$; if it meets $S$ we are done, so suppose it does not. As $G$ is connected, take a shortest path
$q_c,w_1,\dots,w_d=p_x$ from $V(Q)$ to $S$, so $d\ge1$ and $w_1,\dots,w_{d-1}$ lie outside $V(Q)\cup S$. Let $R$
be the part of $P$ from $p_x$ to its farther end, of order $M\ge(m+1)/2$. The walks
\[
  (q_1,\dots,q_c,w_1,\dots,w_{d-1})R\quad\text{and}\quad(q_{m+1},\dots,q_c,w_1,\dots,w_{d-1})R
\]
are paths of orders $c+d-1+M$ and $m+2-c+d-1+M$, which sum to $m+2d+2M\ge 2m+3$. So one of them has order at least
$m+2$; it contains $p_x$, and $m+1$ consecutive vertices of it around $p_x$ form a long path meeting $S$.
Both ends of $P$ are then open by the remark after Lemma~\ref{lem:ext}. For the last sentence, apply this with
$m-1$ in place of $m$, and so on; paths of every smaller order exist because a long path does.
\end{proof}

Corollary~\ref{cor:conn} has the shape of Parsons's theorem~\cite{Pa}, with the cycle condition replaced by open
ends: by induction on the order it gives that every shorter path is a subpath of a path of order $m+1$. Neither
hypothesis implies the other. A path with $r$ edges that lies on a cycle of length at least $r+2$ has both ends
open, so Parsons's hypothesis implies ours (with $m=r$) when every length in $S$ exceeds $r+1$. In the other
direction, join two disjoint $10$-cycles by an edge $uv$ and take $m=2$: every path of order $3$ has both ends open,
because the graph has minimum degree $2$ and no triangle, but a path through $uv$ lies on no cycle. And the
$5$-cycle with $r=4$ and $S=\{5\}$ satisfies Parsons's hypothesis, while its paths of order $5$ have no open end. We
have not compared the two proofs.

\section{Formal verification and computation}

The definitions, Lemma~\ref{lem:open}, Lemma~\ref{lem:ext} and Theorem~\ref{thm:main} are
formalised in Lean~4 (v4.36.0, Mathlib); the formal theorem is the case $3\le k\le n-1$. The formalisation
follows the proof above: a path is a duplicate-free list of vertices
with consecutive entries adjacent, a Hamiltonian cycle is such a list through every vertex, of length at least
three, with its last vertex adjacent to its first, and a path lies on a Hamiltonian cycle if some list can be
appended to it to give one. The formal statement of Lemma~\ref{lem:ext} assumes only that the first vertex of every
long path is open. The build uses no \texttt{sorry} and only the standard axioms (\texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}). Seven mutated statements, each a plausible stronger or wrong claim
(for instance, the conclusion at $k+1$, Lemma~\ref{lem:open} at $k=n$, or Lemma~\ref{lem:ext} without a long path
meeting $P$), are all rejected. Corollary~\ref{cor:conn} is not formalised.

Before the proof was found, an exact checker found no counterexample to Theorem~\ref{thm:main} among all connected
graphs on at most $10$ vertices. Independently, a script that carries out the moves of Lemma~\ref{lem:ext} as an
algorithm completed on every path of order at least $2$, taken up to reversal, to which the lemma applies, in
every connected graph on at most $8$ vertices ($204{,}790$ instances). A third program, sharing no code with these, enumerates all paths and Hamiltonian cycles of
every graph on at most $8$ vertices and confirms Theorem~\ref{thm:main} and Corollary~\ref{cor:conn} there. The Lean
files, the scripts and their outputs are archived on Zenodo,
\href{https://doi.org/10.5281/zenodo.25461738}{doi:10.5281/zenodo.25461738} (all versions), and in the folder
\texttt{k-path-hamiltonian-graphs} of \url{https://github.com/jvvk/mathematics} (tags
\texttt{k-path-hamiltonian-graphs-v1}, \texttt{-v2} and \texttt{-v3}). The Python checks refuse to run under \texttt{python -O}, which would skip their assertions.

\section*{Use of AI}
This work was carried out with an AI system, which originated the mathematics; we record what it did. Claude
Opus~5.5 (Anthropic), working in Claude Code under the author's direction, ran the novelty search (which missed
Parsons's theorem), wrote the
search and checking programs, found the extension lemma and its proof, wrote the Lean formalisation and its
mutation tests, and drafted this note. The author chose the problem, directed the work, and is responsible for
the text. For version~2, OpenAI Codex, asked to referee the released note, found~\cite{Pa} and~\cite{FBZ16} and
the gaps corrected in the proof of Lemma~\ref{lem:ext}; Claude checked each finding against the sources and made
the revision.

\end{document}